\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{graphicx,caption}
\usepackage[section]{placeins}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry,microtype,hyperref}
\hypersetup{hidelinks,pdfauthor={Mark Gladden - Astra 6.2},pdftitle={What a threshold in vacuum stress fluctuations implies for the full energy spectrum}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}\newcommand{\cA}{\mathcal A}
\newcommand{\cH}{\mathcal H}\newcommand{\Om}{\Omega}\newcommand{\spc}{\operatorname{spec}}
\newcommand{\sech}{\operatorname{sech}}\newcommand{\dd}{\,\mathrm d}\newcommand{\supp}{\operatorname{supp}}

\title{What a threshold in vacuum stress fluctuations implies for the full energy spectrum}
\author{Mark Gladden - Astra 6.2\\\small EQP.ai research laboratory}\date{}
\begin{document}\maketitle
\begin{abstract}
An energy density can create pairs out of the vacuum while failing to create single particles. Nevertheless, an exact threshold in its vacuum fluctuations constrains states that it cannot create. For an ordinary local relativistic net with a positive tempered stress measure, local affiliated charge operators on the smooth-energy domain, a bounded-local vector Ward identity for the full Hamiltonian, and a local-unitary entropy bound, we prove that a vacuum stress threshold \(M\) excludes full Hamiltonian spectrum strictly between zero and \(M/(2\pi)\). The argument combines a compact time filter, energy-graph approximation by local unitary preparations, and the local relative entropy bound. In one spatial dimension we use the known free-pair density to bound the variance of separated probes for an invariant-normalized quadratic stress of constant-phase fermion doublets. For arbitrary changing normalized real time filters and nonnegative spatial plateaus, its exponential suppression per containing diamond halfwidth is at most \(M\), and a smooth family attains this rate. This limits what a variance-based certificate can prove, not the actual false-positive probability.
\end{abstract}

\section{What a vacuum measurement misses}
In the full charged Fock space, take a free massive fermion doublet with one-particle rest energy \(m\). A normal-ordered neutral quadratic density applied to the vacuum creates a pair. Its energy spectrum starts at \(2m\), even though the one-particle sector has energy arbitrarily close to \(m\). This factor of two refers to the charged Fock space. In the vacuum representation of the even observable net of this free doublet, there are no one-particle states: the Hamiltonian spectrum and the stress support both start above the vacuum at \(2m\). One must therefore distinguish the spectral support seen by an observable from the spectrum of the generator that it represents. In a general local net there need be no single-particle mass shell to compare with the two-point function. Is an exact hole near zero in the vacuum spectrum of the energy density compatible with arbitrarily soft excitations invisible to that density?

We give a negative answer under a precise operator meaning of local energy density. The bound concerns the Hamiltonian in the stated vacuum representation, including continuous spectrum. It makes no claim about additional charged sectors. We neither generate a mass nor infer an exact hole from data at finitely many frequencies. The proof does not suppose that smearing the density against the vacuum gives a dense set of states. Instead it prepares a low-energy state using the \emph{full} local algebra and tests that state with a local partial charge. Longo's relative entropy inequality \cite{Longo} bounds the information available to the test by the product of energy and region size. Filtering the partial charge suppresses its vacuum fluctuations exponentially in the same size.

The second question concerns the price of that suppression. The free-pair example is simple enough to give a lower bound valid for \emph{every} normalized real temporal filter within a prescribed time interval, even if its shape changes or it changes sign. The nonnegative spatial profile, equal to one on its plateau, may also change with the time interval. Here the gap in the joint energy--momentum spectrum and the conservation zero of the density must both be retained. The result measures the cost per physical observation radius, rather than merely per unit time.

\section{A weak gap from local charges}
Work in units \(c=\hbar=1\) on \((1+d)\)-dimensional Minkowski space, \(d\ge1\). Write \(D(b)=\{(t,x):|t|+|x|<b\}\), including translates as needed. Let \(H\) denote the time-translation generator. We use the following hypotheses.

\begin{enumerate}
\item \textbf{Vacuum net.} The full ordinary (not graded) vacuum net \(O\mapsto\cA(O)\) consists of von Neumann algebras. It is isotonic, local, and covariant under a strongly continuous unitary representation of spacetime translations. The joint spectrum is in the closed forward cone. The normalized invariant vacuum \(\Om\) is unique, is cyclic and separating for double cones, and the union of bounded-region algebras generates \(B(\cH)\).
\item \textbf{Affiliated partial charges.} For real smooth compactly supported time and space tests \(g,h\), the vacuum-subtracted energy density defines a closed symmetric partial charge \(Q(g,h)\) affiliated with the double-cone algebra of each double cone containing its spacetime support. Its operator domain contains \(\mathcal D_\infty=\bigcap_{n\ge1}D(H^n)\). For the \emph{same} realization,
\begin{equation}\label{e:measure}
 \|Q(g,h)\Om\|^2=\int|\widehat g(p^0)|^2|\widehat h(\mathbf p)|^2\dd\sigma(p)
\end{equation}
with a positive tempered measure on the forward cone, supported where \(p^0\ge M>0\). We use unnormalized Fourier transforms with positive time and negative space exponents.
\item \textbf{Ward identity on prepared vectors.} For a bounded time-translation norm-smooth local operator \(A\), a time test of integral one, and \(h=1\) on the full spatial causal shadow of \(A\) throughout \(\supp g\), require the vector Ward identity
\begin{equation}\label{e:ward}
 Q(g,h)A\Om=AQ(g,h)\Om+HA\Om .
\end{equation}
In particular all products here must exist on the asserted domains. A distributional conservation law or a commutator form on a smaller core does not by itself establish this hypothesis.
\item \textbf{Local entropy bound.} We use the local-unitary entropy bound: for a unitary \(U\) in \(\cA(D(b))\) and \(\Phi=U\Om\in D(H)\),
\begin{equation}\label{e:entropy}
 S_{\cA(D(b))}(\Phi\Vert\Om)\le 2\pi b\,\langle\Phi,H\Phi\rangle .
\end{equation}
This is the local-preparation case of \cite[Prop.~2.8 and Cor.~2.11]{Longo}. A unitary in the algebra leaves the vacuum state unchanged on its commutant. One need not infer commutant localization for arbitrary field states.
\end{enumerate}

\begin{theorem}\label{th:gap}
Under these hypotheses, \(\spc(H)\cap(0,M/(2\pi))=\varnothing\).
\end{theorem}
Write \(\Delta=\inf(\spc(H)\setminus\{0\})\) for the gap of this Hamiltonian and \(m_T\) for the infimum of positive energy in the vacuum stress support. When both are finite and the subtracted measure has no vacuum atom, the theorem gives \(m_T\le2\pi\Delta\), not a universal bound \(m_T\le2\Delta\). The theorem leaves the endpoint \(M/(2\pi)\) open.

\subsection{A local approximation of the generator on one prepared state}
For \(L>0\) the continuous Dolph--Chebyshev window \cite[eq.~(76)]{Klauder} supplies the entire function
\[
 F_L(z)=\frac{\cos(L\sqrt{z^2-M^2})}{\cosh(ML)},\qquad F_L(0)=1.
\]
The numerator is a power series in \(z^2-M^2\). For completeness its inverse transform is supported in \([-L,L]\): it is the time-\(L\) kernel of the one-dimensional hyperbolic equation \(\partial_L^2 k=(\partial_t^2+M^2)k\) with data \((\delta_0,0)\), divided by \(\cosh(ML)\). Equivalently, in the Paley--Wiener--Schwartz theorem the type estimate follows from \(|\operatorname{Im}\sqrt{z^2-M^2}|\le\sqrt{(\operatorname{Im}z)^2+M^2}\le|\operatorname{Im}z|+M\). Convolve this compactly supported distribution with a fixed real, even smooth probability density \(\eta\) of halfspan \(\delta>0\). The resulting real \(g_L\) has integral one, support in \([-L-\delta,L+\delta]\), and
\begin{equation}\label{e:filter}
 |\widehat g_L(E)|\le |\widehat\eta(E)|\sech(ML)\quad(|E|\ge M).
\end{equation}
There is no assertion of exponential Fourier decay for a single compact bump: the window varies with \(L\).

Figure~\ref{fig:window} separates the frequency and localization costs in this construction.
\begin{figure}[tbp]
\centering\includegraphics[width=.94\linewidth]{figures/window-geometry.pdf}
\caption{\textbf{One filter, two constraints.} A: the unmollified window $F_L$ at $ML=3$. On $E\ge M$ its oscillations stay between $\pm\sech(ML)$ (dashes); smoothing multiplies the curve by $\widehat\eta$. B: a one-dimensional spacetime section. The separated test fits in the rectangle $|t|\le T$, $|x|\le S$; green denotes the spatial plateau, not the entire support. The smallest centered closed diamond containing the illustrated rectangle has halfwidth $T+S$. Here $T=L+\delta$, $R=(1+\epsilon/2)L$ and $S=(1+\epsilon)L$ in the construction below. Affiliation uses a slightly larger open diamond.}\label{fig:window}
\end{figure}

Fix a smooth local unitary \(U\) in a centered double cone \(D(a)\) of fixed radius. For \(\epsilon>0\) take a real compact smooth \(h\) equal to one on \(|x|\le1+\epsilon/2\) and supported on \(|x|\le1+\epsilon\), and set \(h_L(x)=h(x/L)\). For large \(L\) the causal shadow fits in its plateau. Use a containing open diamond of halfwidth \(b_L=(2+\epsilon)L+O(1)\), with a positive collar. Set \(Q_L=Q(g_L,h_L)\) and \(v_L=\|Q_L\Om\|^2\). Since \(|\widehat h_L|\le L^d\|h\|_1\), \eqref{e:measure} and \eqref{e:filter} imply
\[
 v_L\le C L^{2d}\sech^2(ML).
\]
Indeed the rapid decay of \(\widehat\eta(p^0)\) controls every polynomial in \(p\) on the forward cone. This justifies integrating against the tempered measure. By \eqref{e:ward}, \(\|(Q_L-H)U\Om\|=\sqrt{v_L}\). It is the exact Ward identity for the prepared vector, not approximation on the vacuum alone, that makes the test work.

\subsection{Preparing an approximate energy eigenvector}
\begin{lemma}\label{l:prep}
If a unit vector \(\psi\perp\Om\) has compact energy support, then \(i\psi\) is in the closure of \(\{U\Om:U\text{ a time-smooth local unitary}\}\) in the graph norm of \(H\).
\end{lemma}
\begin{proof}
The rank-two self-adjoint \(K=\tfrac\pi2(|\psi\rangle\langle\Om|+|\Om\rangle\langle\psi|)\) satisfies \(e^{iK}\Om=i\psi\). Compact energy support makes \(K\) norm-smooth for time translations \(\alpha_t\). Kaplansky density and norm approximation in the quasilocal algebra give a uniformly bounded net of self-adjoint local \(K_j\) converging strongly to \(K\). Smooth each with a fixed smooth compactly supported probability density \(a\): \(K^a_j=\int a(t)\alpha_t(K_j)\dd t\) (strong integral). Locality here means membership in a possibly larger bounded-region algebra containing all the translates. Translation of the smooth kernel makes \(K^a_j\) norm smooth. Its \(k\)th derivative is the integral with \((-1)^k a^{(k)}\) and is uniformly bounded for fixed \(a,k\). These integrals converge strongly to the corresponding derivatives of \(K^a\). One may either use a sequence on a separable cyclic representation or justify the net limit uniformly for translates of each test vector on the compact time interval by uniform boundedness and a finite net of those vectors.

The exponential series yields \(e^{isK^a_j}\to e^{isK^a}\) strongly, uniformly for \(s\in[0,1]\) on each vector. The time-translation derivative of the exponential is the integral of \(i e^{i(1-s)K^a_j}(\partial_\alpha K^a_j)e^{isK^a_j}\) in \(s\). Uniform bounds give strong convergence of these derivatives as well. Acting on \(\Om\), the first derivative agrees with \(iH e^{iK^a_j}\Om\). Finally shrink the support of \(a\) to zero. Both \(K^a\to K\) and \(\partial_\alpha K^a\to\partial_\alpha K\) hold in norm by smoothness of the finite-rank \(K\). For any prescribed vector and graph error we may first fix \(a\), then \(j\), to produce the required unitary.
\end{proof}

\subsection{Reading a local binary outcome}
\begin{proof}[Proof of Theorem~\ref{th:gap}]
Fix \(\lambda>0\) in \(\spc H\), \(0<r<\lambda\), and \(I=[\lambda-r,\lambda+r]\). Closed symmetry suffices even if self-adjointness of a charge has not been established. The self-adjoint block operator
\[
 D_L=\begin{pmatrix}0&Q_L^*\\Q_L&0\end{pmatrix},\qquad
 D(D_L)=D(Q_L)\oplus D(Q_L^*)
\]
is affiliated with the double-cone algebra tensored with \(M_2\). This follows from affiliation of \(Q_L,Q_L^*\) and commutation with diagonal ampliations of the commutant. Compress \(1_I(D_L)\) to the isometric copy \(\xi_+=(\xi,\xi)/\sqrt2\). Its compression is an effect in the original algebra. For \(\xi\in D(Q_L)\), symmetry gives \(D_L\xi_+=(Q_L\xi)_+\). No entropy bound for a net equipped with a local ancilla is needed.

Let \(p_L\) and \(q_L\) be the probabilities of this effect on \(\Phi=U\Om\) and \(\Om\), respectively. Spectral Chebyshev bounds give
\[
 p_L\ge1-\frac{(\|(H-\lambda)\Phi\|+\sqrt{v_L})^2}{r^2},
 \qquad q_L\le \frac{v_L}{(\lambda-r)^2}.
\]
The first bound uses the Ward action on \(\Phi\); the second uses the distance of \(I\) from zero. Data processing and the upper bound \(\log2\) on binary entropy give
\[
 2\pi b_L\langle H\rangle_\Phi \ \ge\
 D_{\rm Bern}(p_L\Vert q_L)\ \ge\ p_L\log(1/q_L)-\log2 .
\]
If \(q_L=0<p_L\), the finite entropy upper bound is already contradicted. For each \emph{fixed} \(U\) with \(\|(H-\lambda)\Phi\|<r\), divide by \(L\) and let \(L\to\infty\). The polynomial factor in \(v_L\) contributes \(o(L)\) to its logarithm, so
\[
 2\pi(2+\epsilon)\langle H\rangle_\Phi\ge
 2M\bigl(1-\|(H-\lambda)\Phi\|^2/r^2\bigr).
\]
Take unit vectors in arbitrarily small spectral intervals about \(\lambda\) disjoint from zero. They exist by the spectral theorem, even if \(\lambda\) is not an eigenvalue. Use Lemma~\ref{l:prep} on each vector and let its graph error and interval width tend to zero. The expectations tend to \(\lambda\) and the squared errors tend to zero. The preparations were not varied during the \(L\)-limit. Letting \(\epsilon\downarrow0\) now gives \(4\pi\lambda\ge2M\).
\end{proof}

Much, Passegger and Verch assume local generation on prepared vectors for nonnegative smearings and split the local energy into the Hamiltonian term and a vacuum fluctuation to bound its expectation \cite[assumption~(E), eq.~(2.10), Thm.~4.1]{MPV}. Verch uses local translation generators in two dimensions but assumes the full mass gap \cite[Sec.~2]{Verch}. For a current with an infrared-regular spectral measure, Morchio and Strocchi show that jointly smeared partial charges applied to the vacuum tend to zero in norm \cite[Prop.~3.1]{MS}. Here the spectral hole is an input only for the stress measure; the conclusion of Theorem~\ref{th:gap} concerns the full Hamiltonian in the specified vacuum representation.

\section{A model in which the filter cost is measurable}\label{s:model}
Theorem~\ref{th:gap} uses an upper variance estimate. To decide whether changing the filter alone could make the method much stronger, one needs a \emph{lower} estimate for an actual stress measure. An abstract measure supported above \(M\) need not have enough weight near its threshold. We now specify a one-dimensional family and give its measure, including the weight that vanishes at zero spatial momentum. We use \(H\) for the Hamiltonian and \(h\) for a spatial test.

\subsection{Normalization and the pair measure}
Take finitely many particle--antiparticle charge doublets, the two labels of a doublet having equal mass \(m_j>0\). For the quadratic, vacuum-normal-ordered minimal stress in the canonical anticommutation relations (CAR) representation, use rapidity one-particle measure \(\dd\theta\) with energy \(m_j\cosh\theta\) and momentum \(m_j\sinh\theta\). Use the invariant crossing normalization \(F(i\pi)=I_{\otimes 2}\), so the spatially integrated number term is \(+H\). In the original two-doublet Federbush model, Castro-Alvaredo and Fring identified the neutral pair as the only nonzero vacuum form factor of the stress trace and found it identical to the free one \cite[eqs.~(94)--(95)]{CF}. Bostelmann, Cadamuro and Mandrysch give the corresponding minimal stress tensor \cite[Thm.~3.2, Lem.~7.5, Thm.~7.6 and the discussion after eq.~(7.26)]{BCM}. We use this normalization and state below the phase restrictions under which the same vacuum calculation applies to finitely many doublets. For a doublet let \(M_j=2m_j\), \(u=(\theta_1+\theta_2)/2\), \(v=(\theta_1-\theta_2)/2\), and set
\[
 E=M_j\cosh u\cosh v,\qquad K=M_j\sinh u\cosh v,\qquad
 s=E^2-K^2=M_j^2\cosh^2v .
\]
Before multiplying by \(\widehat g(E)\widehat h(K)\), the scalar \(00\) pair coefficient and squared norm of its neutral species tensor are
\begin{equation}\label{e:kernel}
 B_{00}=-\frac{i m_j^2}{2\pi}\sinh^2u\,\sinh v
       =-\frac{i K^2}{8\pi}\frac{\sinh v}{\cosh^2 v},\qquad
 \|I_{\otimes2}\|^2=2 .
\end{equation}
The kinematic tensor is proportional to \((K,E)^{\mathsf T}(K,E)\); contracting its first index with \((E,-K)\) gives zero. The resulting \(K^4\) in the variance cannot be replaced by a nonvanishing constant at \(K=0\).

To see the extent of the phase independence, write the exchange of labels \(a,b\) as \(s_{ab}\) times their flip, where \(|s_{ab}|=1\), \(s_{ba}=s_{ab}^{-1}\), \(s_{aa}=-1\). A diagonal multiplier on each word multiplies by \(\prod_{i<j}d_{a_i a_j}\), where \(d_{ab}=-s_{ab}\) for \(a<b\) and \(d_{ab}=1\) otherwise. For adjacent labels the multiplier ratio (original word divided by swapped word) is \(-s_{ab}\); thus the conjugated exchange coefficient is \(s_{ab}/(-s_{ab})=-1\). This unitary fixes the vacuum and commutes with energy and momentum. Use the neutral-doublet phases with \(d_{j+,b}d_{j-,b}=1\) for spectators and \(d_{j+,j-}=1\) within each doublet, in the ordering of charge pairs. The two creation phases cancel on a neutral pair, and a diagonal number term contains a phase and its adjoint. Thus the vacuum calculation is precisely the one for the sum of the free doublet quadratic stresses, not an assertion that the full local field nets coincide. For the pair calculation one may simply take \eqref{e:kernel} as the model definition. Absolute squares alone do not establish the sign of a Ward generator. No operator-domain or local-algebra identification will be deduced from this spectrum.

In the quadratic expansion the convention \(\tfrac12 a^\dagger a^\dagger\) gives the two-particle wavefunction \(B_{00}I_{\otimes2}/\sqrt2\) on the vacuum. The norm factor cancels the squared species norm. Let \(V_j=\|Q_j(g,h)\Om\|^2\), \(M=M_j\) for the next two formulas. Since \(\dd\theta_1\dd\theta_2=2\dd K\dd v/E\),
\begin{align}
 V_j&=\frac1{32\pi^2}\int_{\R}K^4|\widehat h(K)|^2
      \int_{\R}\frac{\sinh^2v}{E\cosh^4 v}|\widehat g(E)|^2\dd v\dd K .
      \label{e:vrap}
\end{align}
At fixed \(K\) and \(v>0\), \(\dd E/\dd v=\sqrt{s}\sqrt{s-M^2}/E\). Transform on the positive half-line and include the other sign of \(v\). This gives the exact joint-density identity
\begin{equation}\label{e:vdens}
 V_j=\frac{M^2}{16\pi^2}
 \int_{\R}K^4|\widehat h(K)|^2
 \int_{\sqrt{M^2+K^2}}^\infty
 \frac{\sqrt{E^2-K^2-M^2}}{(E^2-K^2)^{5/2}}
 |\widehat g(E)|^2\dd E\dd K .
\end{equation}
No pointwise inverse derivative is needed at the threshold. Orthogonality of doublet sectors gives \(V=\sum_jV_j\). The smallest energy in the support of the unsmeared measure is \(M=\min_j M_j\) despite the two kinematic zeros: every neighborhood of \((K,E)=(0,M)\) meets the open set of strictly positive density. We use this minimum for the rest of the paper.

For a free doublet, \eqref{e:vdens} is the spectral density of Cappelli, Friedan and Latorre \cite[eqs.~(2.1), (2.3), (2.21)]{CFL} in energy--momentum coordinates. One doubles their Majorana density for a Dirac doublet, converts their stress normalization to the canonical one, and changes from invariant mass to energy at fixed momentum. This reproduces the prefactor as well as the threshold and the conservation zero. The density is an input to the variance bounds below, not a new free-field spectral law.

Figure~\ref{fig:pair} shows why neither the support threshold nor the conservation zero alone describes the weight sampled by a probe.
\begin{figure}[tbp]
\centering\includegraphics[width=.97\linewidth]{figures/pair-spectrum.pdf}
\caption{\textbf{Support is not density.} A: the pair threshold $E=\mu(K)=\sqrt{M^2+K^2}$. The open region above it contributes except on the dashed line $K=0$; the support as a closed set still touches $(K,E)=(0,M)$. B: slices of the unsmeared joint density in \eqref{e:vdens}, without test-function weights. With $k=K/M$ and $e=E/M$, the ordinate is $k^4\sqrt{e^2-k^2-1}/(e^2-k^2)^{5/2}$, omitting the common factor $M^2/(16\pi^2)$. Each slice starts at its own threshold. The $k=0$ slice vanishes identically.}\label{fig:pair}
\end{figure}

\subsection{An all-filter estimate in a weighted half-line norm}
Landau and Pollak bound the fraction of ordinary Fourier energy that can lie in a given band \cite{LP}. Here the out-of-band norm carries the weight of the pair spectrum. The estimate below uses a classical Hardy-space point evaluation; weighted boundary norms with prescribed interior data also occur in form-factor bounds \cite[Secs.~2--3]{Abbas}. The application is to the actual variance, with the cost measured per containing radius.

\begin{lemma}\label{l:hardy}
For real \(g\in C_c^\infty(\R)\) of integral one supported in an interval of length at most \(2T\), and \(\mu>0\),
\[
 \int_\mu^\infty \frac{\sqrt{E^2-\mu^2}}{E^5}|\widehat g(E)|^2\dd E
 \ \ge\ \frac{\pi}{32\mu^3}e^{-2\mu T}.
\]
Neither nonnegativity of \(g\) nor a bound on its \(L^1\) norm uniform in \(T\) is required.
\end{lemma}
\begin{proof}
Translation only changes the Fourier phase on the real axis, so use a centered interval. With \(f=\widehat g\), the even entire \(e(z)=(f(z)+f(-z))/2\) satisfies \(e(0)=1\) and \(e(x)=\operatorname{Re} f(x)\) on \(\R\). Write \(e(z)=A(z^2)\) and \(F(z)=A(z^2+\mu^2)\), so \(F(i\mu)=1\). If \(w^2=z^2+\mu^2\), then
\[
 2(\operatorname{Im}w)^2=|z^2+\mu^2|-\operatorname{Re}(z^2+\mu^2)
 \le |z|^2-\operatorname{Re}(z^2)=2(\operatorname{Im}z)^2 .
\]
The bound \(|e(w)|\le\|g\|_1e^{T|\operatorname{Im}w|}\) gives type at most \(T\), including for \(zF(z)\); this function is square-integrable on the real line by rapid decay. By the \(L^2\) Paley--Wiener theorem \cite{PW}, \(zF(z)\) is the transform of an \(L^2\) function supported in \([-T,T]\). The transform after multiplication by \(e^{iTz}\) therefore has inverse support in \([0,2T]\); on a horizontal line of height \(y>0\) the inverse is multiplied by \(e^{-yt}\). Plancherel bounds its norm there uniformly in \(y\). Consequently
\[
 B(z)=e^{iTz}zF(z)/(z+i\mu)^3
\]
is in the upper half-plane Hardy space \(H^2\). Cauchy's formula for \(H^2\), Cauchy--Schwarz, and \(\int_\R (x^2+\mu^2)^{-1}\dd x=\pi/\mu\) yield
\[
 \frac{e^{-2T\mu}}{64\mu^4}=|B(i\mu)|^2
 \le \frac{1}{4\pi\mu}\int_\R\frac{x^2|F(x)|^2}{(x^2+\mu^2)^3}\dd x .
\]
The last integrand is even. Put \(E=\sqrt{x^2+\mu^2}\) for \(x>0\), obtaining the claimed weight, and use \(|e(E)|\le|f(E)|\).
\end{proof}

\begin{theorem}\label{t:var}
Set \(\mu(K)=\sqrt{M^2+K^2}\). For any \(g\) as in Lemma~\ref{l:hardy} and real \(h\in C_c^\infty(\R)\), the actual vacuum variance satisfies
\begin{equation}\label{e:lower}
 V(g,h)\ge\frac{M^2}{512\pi}\int_{\R}
 \frac{K^4|\widehat h(K)|^2}{\mu(K)^3}e^{-2T\mu(K)}\dd K .
\end{equation}
For fixed nonzero \(h_0\in C_c^\infty(\R;\R)\) put \(h_R(x)=h_0(x/R)\). If \(R,T\to\infty\) with \(T/R^2\to0\), then, along every sequence of such time filters,
\[
 \liminf R^3e^{2MT}V(g,h_R)\ \ge\ \frac{\|h_0''\|_2^2}{256M}.
\]
\end{theorem}
\begin{proof}
In \eqref{e:vdens} keep one doublet of minimum mass. The denominator gives \((E^2-K^2)^{-5/2}\ge E^{-5}\), precisely the direction required for a lower bound. Lemma~\ref{l:hardy} at each \(K\) and Tonelli's theorem give \eqref{e:lower}. For the scaled test use \(\widehat h_R(K)=R\widehat h_0(RK)\), \(z=RK\). The prefactor from the Fourier transform, the fourth-order zero and integration is \(R^{-3}\). For fixed \(z\), \(0\le T(\mu(z/R)-M)\le Tz^2/(2MR^2)\to0\). The rescaled integrand after removing the common exponential is dominated by \(M^{-3}z^4|\widehat h_0(z)|^2\). Dominated convergence on the lower bound and Plancherel in our convention give the coefficient, strictly positive since no nonzero compactly supported smooth function is affine.
\end{proof}

\section{The cost of a spatial plateau}\label{s:cost}
The spatial support cannot be fixed while the time window grows and the charge continues to implement time translations on a fixed local preparation. We first allow the spatial \emph{shape} to change at every scale.
\begin{theorem}\label{t:cost}
Suppose \(0<R<S\), \(h\) is smooth, nonnegative, equals one on \([-R,R]\), and is supported on \([-S,S]\). For every real \(g\) as in Lemma~\ref{l:hardy},
\begin{equation}\label{e:pos}
 V(g,h)\ge
 \frac{M^2R^2}{1280\pi S^5\mu_S^3}\exp(-2T\mu_S),\qquad
 \mu_S=\sqrt{M^2+S^{-2}}.
\end{equation}
Take a fixed preparation in \(D(a)\), a time window centered on \([-T,T]\), a full causal plateau \(R>T+a\) and a containing diamond of halfwidth \(b=T+S+\delta_{\rm loc}\) with \(\delta_{\rm loc}>0\). For \(T\to\infty\) and fixed reference variance \(V_*>0\),
\[
 \limsup \frac{-\log(V/V_*)}{b}\le M .
\]
There are smooth families with \(b=2T+O(1)\) attaining this exponent.
\end{theorem}
\begin{proof}
For \(|K|\le1/S\) we have \(\cos(Kx)\ge1/2\) on the support, so \(\operatorname{Re}\widehat h(K)\ge R\), without symmetry or an upper bound on \(h\). Restrict \eqref{e:lower} to this band and integrate \(K^4\), whose integral over this band is \(2/(5S^5)\). This proves \eqref{e:pos}. Taking minus logarithms, the leading term is \(2T\mu_S\); the rest is bounded above by \(5\log S-2\log R+3\log\mu_S+O(1)\) in fixed units. The logarithms divided by \(T+S\) vanish, \(S>T+a\), and \(\mu_S\to M\). If the logarithm of \(V_*/V\) is negative it already obeys the asserted ceiling. When \(S/T\to\rho\in[1,\infty]\) the same proof gives \(2M/(1+\rho)\), interpreted as zero for \(\rho=\infty\).

For attainment, take the filter \(g_L\) of \eqref{e:filter} with \(T=L+\delta\). In \eqref{e:vrap} use \(E\ge M_j\cosh v\), \(|\widehat g_L(E)|\le\sech(ML)\), and
\(\int_\R \sinh^2v/\cosh^5v\dd v=\pi/8\), by \(t=\tanh v\). Plancherel gives the matching upper estimate
\[
 V(g_L,h)\le \frac{\|h''\|_2^2}{128}
        \left(\sum_j M_j^{-1}\right)\sech^2(ML).
\]
With a fixed smooth nonnegative probability bump \(\zeta\) supported in \([-d,d]\), take \(h=\mathbf1_{[-R-d,R+d]}*\zeta\). It equals one on \([-R,R]\) and is supported on \([-S,S]\) for \(S=R+2d\). For sufficiently large \(R\) its second derivative is the difference of disjoint translates of \(\zeta'\), so \(\|h''\|_2^2=2\|\zeta'\|_2^2\). Set \(R=T+a+\delta_0\) and keep the positive collars fixed. The upper estimate and \eqref{e:pos} squeeze \(-\log(V/V_*)/T\) to \(2M\); then \(b/T\to2\). This is equality of asymptotic exponents, not a common leading prefactor or a finite-window optimizer.
\end{proof}

For the nonnegative spatial profiles, Figure~\ref{fig:cost} expresses the bound per containing radius. Its left endpoint is a limit of admissible windows; no finite window here has $S=T$.
\begin{figure}[tbp]
\centering\includegraphics[width=.87\linewidth]{figures/radius-cost.pdf}
\caption{\textbf{Wider spatial support lowers the rate ceiling per radius.} For $S/T\to\rho\ge1$, the curve bounds $\limsup[-\log(V/V_*)]/(Mb)$ from above in Theorem~\ref{t:cost}. The marked values at $\rho=1,2,3,5$ are $1,2/3,1/2,1/3$. Fixed-width smooth collars attain the left endpoint. The region under the envelope does not assert that every rate is attained. This is a variance bound for this model and class of separated tests, not a bound on the optimal probability of error.}\label{fig:cost}
\end{figure}

The same lower functional quantifies a different geometry for a \emph{fixed} signed shape \(h_0=1\) on \([-1,1]\), with support in \([-s,s]\), \(s>1\). The support radius of \(h_R\) is bounded by \(sR\). For fixed \(Z>0\), restrict \eqref{e:lower} to \(|K|\le Z/R\). The result is bounded below by
\[
 \frac{M^2\,e^{-2T\mu(Z/R)}}{512\pi R^3\mu(Z/R)^3}
 \int_{-Z}^{Z}z^4|\widehat h_0(z)|^2\dd z .
\]
The integral is positive by analyticity and injectivity of the Fourier transform. With \(R>T+a\) this yields the ceiling \(2M/(1+s)\) per chosen halfwidth \(T+sR+\delta_{\rm loc}\), attained when \(R=T+O(1)\) by the same time filters since \(\|h_R''\|_2^2=R^{-3}\|h_0''\|_2^2\). A thin collar \(\ell=s-1\) also costs curvature: on either outward collar \(q=h_0''\) has \(\int_0^\ell q=0\) and \(\int_0^\ell(\ell-y)q(y)\dd y=-1\). Subtract the constant \(\ell/2\) from the weight and apply Cauchy--Schwarz to get \(\int q^2\ge12/\ell^3\) per collar. Taking fixed \(s\downarrow1\) \emph{after} the scale limit is not a theorem about arbitrary varying signed profiles.

\subsection{Where a lower-bound method stops}
Indeed the right side of \eqref{e:lower}, considered on real signed smooth plateaus at fixed \(M,T,R,S\), has infimum zero. To see this, denote its Fourier weight (without its constant) by \(w(K)\). In \(L^2(w\dd K)\), Fourier transforms of test functions supported in any open collar \(J\subset(R,S)\) are dense. If \(F\) is orthogonal to all of them, \(w\overline F\) lies in \(L^1\) with exponential moments of all orders less than \(T\), by Cauchy--Schwarz. Its Fourier transform is holomorphic in a strip and vanishes on \(J\) by orthogonality, hence identically; Fourier uniqueness gives \(F=0\). Approximate the negative transform of a given plateau by such corrections. Taking their real parts in physical space is a contraction in the even weighted Fourier norm and preserves their support. This gives the infimum, even with reflection-averaging if an even plateau is prescribed. A bounded \(L^2([-S,S])\) subsequence would have a weak limit still one on the plateau; its image under the bounded weighted Fourier map would have to vanish. This is impossible by injectivity since \(w>0\) almost everywhere. Here \(T>0\) is essential to the strip argument. The infimum concerns only the lower functional; it neither constructs a small actual variance nor reverses \eqref{e:lower}.

Finally a small variance and a small probability are not equivalent statements. Suppose a variance certificate \(R_{\rm var}\ge V>0\) gives \(q\le Q=\min(1,\kappa R_{\rm var})\), with \(|\log(\kappa V_*)|=o(b)\). Then
\[
 -\log Q\le\max\{0,-\log(\kappa V)\}.
\]
Theorem~\ref{t:cost} bounds the exponential rate of \(Q\), not that of \(q\). To see the difference explicitly, a centered variable taking the values \(\pm\sqrt{V/q}\) with probabilities \(q/2\) each and otherwise zero has variance \(V\), yet for \(0<q<\min(1,V)\) its probability of modulus at least one is exactly \(q\). No positive lower bound on \(q\) at fixed \(V\) follows. In the binary argument using only the guaranteed term \(p\log(1/Q)-\log2\) and the upper bound \(2\pi b\langle H\rangle\), the variance-certificate exponent \(M\) can therefore support an exclusion endpoint no larger than \(M/(2\pi)\) in this model and class of nonnegative spatial profiles. We do not bound optimal quantum tests, nonseparated probes, the full relative entropy, or the true spectral-gap ratio by this argument.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begin{thebibliography}{99}
\bibitem{Longo} R. Longo, \emph{A Bekenstein-type bound in QFT}, Commun. Math. Phys. \textbf{406} (2025), 95. \href{https://doi.org/10.1007/s00220-025-05261-1}{doi:10.1007/s00220-025-05261-1}.
\bibitem{BCM} H. Bostelmann, D. Cadamuro and J. Mandrysch, \emph{Quantum energy inequalities in integrable models with several particle species and bound states}, Ann. Henri Poincar\'e \textbf{25} (2024), 4497--4542, \href{https://doi.org/10.1007/s00023-023-01409-8}{doi:10.1007/s00023-023-01409-8}; \href{https://arxiv.org/abs/2302.00063v2}{arXiv:2302.00063v2}.
\bibitem{Klauder} J. R. Klauder, A. C. Price, S. Darlington and W. J. Albersheim, \emph{The theory and design of chirp radars}, Bell Syst. Tech. J. \textbf{39} (1960), 745--808, esp. eq.~(76).
\bibitem{PW} R. E. A. C. Paley and N. Wiener, \emph{Fourier Transforms in the Complex Domain}, American Mathematical Society Colloquium Publications \textbf{19}, 1934.
\bibitem{MPV} A. Much, A. G. Passegger and R. Verch, \emph{An approximate local modular quantum energy inequality in general quantum field theory} (2022), \href{https://arxiv.org/abs/2210.01145v2}{arXiv:2210.01145v2}.
\bibitem{Verch} R. Verch, \emph{The averaged null energy condition for general quantum field theories in two dimensions}, J. Math. Phys. \textbf{41} (2000), 206--217, \href{https://doi.org/10.1063/1.533130}{doi:10.1063/1.533130}.
\bibitem{MS} G. Morchio and F. Strocchi, \emph{Charge density and electric charge in quantum electrodynamics}, J. Math. Phys. \textbf{44} (2003), 5569--5587, \href{https://doi.org/10.1063/1.1623928}{doi:10.1063/1.1623928}.
\bibitem{CF} O. A. Castro-Alvaredo and A. Fring, \emph{Form factors from free fermionic Fock fields, the Federbush model}, Nucl. Phys. B \textbf{618} (2001), 437--464, \href{https://arxiv.org/abs/hep-th/0107015v2}{arXiv:hep-th/0107015v2}.
\bibitem{CFL} A. Cappelli, D. Friedan and J. I. Latorre, \emph{$c$-theorem and spectral representation}, Nucl. Phys. B \textbf{352} (1991), 616--670, \href{https://doi.org/10.1016/0550-3213(91)90102-4}{doi:10.1016/0550-3213(91)90102-4}.
\bibitem{LP} H. J. Landau and H. O. Pollak, \emph{Prolate spheroidal wave functions, Fourier analysis and uncertainty---II}, Bell Syst. Tech. J. \textbf{40} (1961), 65--84, \href{https://doi.org/10.1002/j.1538-7305.1961.tb03977.x}{doi:10.1002/j.1538-7305.1961.tb03977.x}.
\bibitem{Abbas} G. Abbas, B. Ananthanarayan, I. Caprini, I. Sentitemsu Imsong and S. Ramanan, \emph{Theory of unitarity bounds and low energy form factors}, Eur. Phys. J. A \textbf{45} (2010), 389--399, \href{https://arxiv.org/abs/1004.4257v2}{arXiv:1004.4257v2}.
\end{thebibliography}
\end{document}